\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1.04in,vmargin=0.93in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Arbitrarily large protected mergers for the 3x-1 and 3x+1 maps},
pdfauthor={David H. Millner},pdfsubject={Finite coalescence in Collatz dynamics}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Smap}{S}
\newcommand{\Tmap}{T}
\title{Arbitrarily large protected mergers for the\\ \(3x-1\) and \(3x+1\) maps}
\author{David H. Millner\\[-2pt]
\small \href{https://orcid.org/0009-0006-7819-9904}{ORCID 0009-0006-7819-9904}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each of the shortcut maps \(x\mapsto x/2\) on even integers and
\(x\mapsto(3x\pm1)/2\) on odd integers, we construct arbitrarily large
sets of distinct positive starts that reach the same value at the
same clock and with the same number of odd departures. Every nonempty
prefix of each trajectory, including the merger, lies strictly above
that trajectory's own start. In fact, for each desired multiplicity
such sets exist at every sufficiently large clock. The proof uses
a parity construction for the minus sign, a Chinese remainder
argument to double the multiplicity, and reflection followed by a
common dyadic lift for the plus sign. No computer search is needed.
\end{abstract}
\noindent\textit{2020 Mathematics Subject Classification.} 11B83 (primary), 37P99 (secondary).\\
\noindent\textit{Keywords.} Collatz maps, coalescence, strict prefix protection, parity words.

\section{Statement and context}
Let \(\Smap\) denote the minus shortcut and \(\Tmap\) the plus shortcut.
For either map \(U\), the \emph{grade} at clock \(p\) is the number of
odd departures among \(x,U(x),\ldots,U^{p-1}(x)\). A finite set of
distinct positive starts forms a \emph{protected merger} at clock \(t\)
if all endpoints \(U^t(x)\) agree, all grades at \(t\) agree, and
\[
  U^p(x)>x\qquad (x\text{ in the set},\ 1\le p\le t).
\]
Thus protection is measured against each start separately, not against
a common lower bound. Partial meetings before \(t\) are permitted.
For a fixed clock, the multiplicity is finite because each endpoint
has at most \(2^t\) preimages.

\begin{theorem}\label{thm:main}
For every integer \(M\ge1\) there is a clock \(t_0\) such that at
each \(t\ge t_0\) both \(\Smap\) and \(\Tmap\) admit protected
mergers of at least \(M\) distinct positive starts. More precisely,
every finite protected merger for \(\Smap\) has a counterpart for
\(\Tmap\) with the same clock, grade, and multiplicity.
\end{theorem}

The distinction from earlier coalescence results is the simultaneous
requirement of arbitrary multiplicity, a common clock and grade, and
protection on every branch. Petojevi\'c and Tamura
\cite[Corollaries~11.12--11.13]{PT} give density-one balanced
coalescence for each fixed gap for either sign, without the
strict prefix requirement. Cassian Mahler
\cite[Sections~3--4]{Cassian} constructs unbounded counted
coalescence without the all-branch protection requirement, and
studies pairs with an expanding prefix coefficient on the larger
branch. Weaver \cite[Theorem~1]{WeaverSync} gives a counted
synchronization bound for growing blocks without this strict prefix
condition. Frinkle and Nikzad \cite[Theorem~5.18]{FN} obtain
equal-clock, equal-grade dyadic meetings without requiring
above-start prefixes. Weaver's protected pair constructions
\cite{WeaverPairs} work at equal elapsed time; his growing Mersenne
blocks \cite[Section~4]{WeaverMersenne} concern meetings before first
descent but do not require equal original elapsed clocks and grades
across a whole block. The present theorem is an existence result
about finite trajectories with freely chosen starts. It neither gives
a merger for arbitrary prescribed starts nor asserts convergence.

\section{Affine identities and dyadic lifts}
For \(p\) prescribed departures with parities \(d_i\in\{0,1\}\),
write \(g_p=\sum_{i<p}d_i\) and set \(A_0=0\),
\(A_{p+1}=3^{d_p}A_p+d_p2^p\). Direct iteration gives
\begin{equation}\label{eq:affine}
  2^p\Smap^p(x)=3^{g_p}x-A_p,\qquad A_p\ge0.
\end{equation}
For \(\Tmap\), the same formula holds with \(+A_p\) for the same
parity word. In particular a positive protected prefix for
\(\Smap\) necessarily has slope \(3^{g_p}/2^p>1\).

For either sign, if we replace \(x\) by \(x+q2^u\) with \(q\in\Z\),
then the first \(u\) departures are unchanged and the difference
at each \(p\le u\) is
\begin{equation}\label{eq:lift}
  q\,2^{u-p}3^{g_p}.
\end{equation}
Indeed this difference is even before each of those departures, so
both trajectories use the same branch. This proves the formula by
induction, including for negative starts if we extend the maps to
\(\Z\) by parity. A nonnegative lift preserves a protected prefix
of \(\Smap\): its margin over the new start increases by
\(q2^{u-p}(3^{g_p}-2^p)\). Conversely, once a finite parity word
with strictly expanding nonempty prefixes is realized, a
sufficiently large lift enforces all the strict margins.

\section{A protected pair in a prescribed residue class}
\begin{lemma}\label{lem:pair}
For every integer \(b\ge0\) there are a positive multiple \(D\) of
\(3^b\), a clock \(u\), and a class \(x\equiv r\pmod{2^u}\) such that
for all sufficiently large \(x\) in the class, the pair \(x,x+D\)
forms a protected merger for \(\Smap\) at \(u\). In particular
\(x\) may also be chosen arbitrarily large in any prescribed residue
class modulo \(3^b\).
\end{lemma}

\begin{proof}
\textit{State variables.}
At a current clock \(p\), write \(z_x,z_y\) for the states of
\(x\) and \(y=x+D\). Write their grades as \(k+h,k\), respectively.
We keep \(h\ge0\) (and may exchange labels when \(h=0\)). Put
\[
 L=\frac{3^k}{2^p},\qquad E=3^h z_y-z_x,\qquad
 G=\frac{E}{3^hL}.
\]
A common lift of the inputs by \(2^p\) fixes \(E\) and toggles both
current parities, by \eqref{eq:lift}. Thus for even \(E\) the
available pairs are \(00,11\); for odd \(E\) they are \(10,01\).
Choosing either available pair fixes the next binary digit of
the source class without changing the prior choices. Write \(i,j\)
for the departure bits in \(x,y\) order. Substitution gives
\[
\begin{array}{c|c|c}
ij & h' & E'\\ \hline
00&h&E/2\\
11&h&(3E+1-3^h)/2\\
10&h+1&(3E+1)/2\\
01&h-1&(E-3^{h-1})/2
\end{array}
\qquad
 L'=\frac{3^j}{2}L,\qquad
 G'-G=-\frac{j}{3L}+\frac{i}{3^{h+1}L}.
\tag{3}\label{eq:updates}
\]
The row \(01\) is used only when \(h\ge1\).

\medskip\noindent\textit{Initialization.}
Take \(m=2000\) and choose \(1\le C<256\) such that
\(3^{m+b}C\equiv-1\pmod{256}\). Let \(D=2^m3^bC\).
Prescribe \(m\) common odd departures by taking
\(x\equiv1\pmod{2^m}\). Now \(h=0\) and \(E=3^{m+b}C\).
Take eight successive \(10\) departures: each multiplies \(E+1\)
by \(3/2\), so the divisibility of \(E+1\) by \(2^8\) at the
start makes every required \(E\) odd. At the end,
\[
  h=8,\qquad E>0,\qquad L=W:=\frac{(3/2)^{2000}}{256}.
\]
Both slopes have been strictly greater than one at every nonempty
prefix so far.

\medskip\noindent\textit{Crossing.}
While \(E>0\), use the following choices.
\begin{itemize}
\item For even \(E\), take \(11\) when \(L\le W\) and \(00\) otherwise.
\item For odd \(E\) and \(h=8\), take the mismatch with even \(E'\).
The two candidate values differ by \(E+(1+3^7)/2\), an odd integer.
\item For odd \(E\) and \(h=7\) or \(9\), take the mismatch that
returns \(h\) to \(8\).
\end{itemize}
Here \(7\le h\le9\), and there cannot be three successive
mismatches. In any subinterval with \(c\) common steps and \(v\)
mismatches, \(v\le2c+2\). The number of \(y\)-odds contributed
by the mismatches is \((v-\Delta h)/2\), where
\(|\Delta h|\le2\). Thus if all the common steps in a subinterval
are odd, its multiplier of \(L\) is at least
\[
 \frac{(3/2)^c(\sqrt{3}/2)^v}{3}
 \ \ge\ \frac{(9/8)^c}{4}\ \ge\ \frac14.
\]
If all the common steps are even, the multiplier is at most
\(3(\sqrt{3}/2)^v2^{-c}\le 3\). Immediately after a common even
step \(L>W/2\); immediately after a common odd step
\(L\le3W/2\). Apply the lower estimate from just after the last
common even step, and the upper estimate from just after the last
common odd step, using initialization when the respective step
does not exist. At each clock, including the exit clock, this gives
\[
  W/8\le L\le 9W/2.
\]

If the crossing phase were infinite, the number \(N_y\) of
\(y\)-odds since initialization would tend to infinity because
\(L/W=3^{N_y}/2^r\ge1/8\) after \(r\) steps. The number \(N_x\)
of \(x\)-odds is at most \(N_y+1\). Summing \eqref{eq:updates},
using even the weaker bounds \(W/18\le L\le5W\), gives
\[
  G-G_{\rm init}\le -\frac{N_y}{15W}
                 +\frac{18(N_y+1)}{3^8W}.
\]
The right side tends to minus infinity, contrary to \(E>0\).
At the first clock with \(E\le0\) we have \(|E|\le3^9\):
only \(11\) and \(01\) can cross, and their negative offsets
in \eqref{eq:updates} have magnitudes less than \(3^9\).

\medskip\noindent\textit{Cleanup.}
For positive \(h\), if \(E=0\) first take \(11\) to make it
nonzero. Strip factors of two from nonzero \(E\) with \(00\) steps
and take \(01\) when \(E\) is odd, reducing \(h\) by one. The bound
\(|E|\le3^9\) persists: an \(01\) step has output magnitude at most
\((3^9+3^8)/2\). At most fourteen halvings are needed per level
since \(3^9<2^{15}\). This stage costs at most \(9\cdot16\) steps.

At \(h=0\), exchange labels if necessary so that \(d=E\ge0\).
Stop if \(d=0\), and use \(00\) if \(d>0\) is even. For odd \(d>0\)
take \(10\), strip factors of two from \((3d+1)/2\), then take
\(01\). The lead returns to zero and the new difference lies
in \([0,(3d-1)/4]\). In either case a round contracts the difference
by a factor at most \(3/4\) and takes at most sixteen steps, since
\((3\cdot3^9+1)/2<2^{15}\). There are at most forty rounds, as
\(3^9(3/4)^{40}<1\). The overall cleanup takes at most
\(16(9+40)=784\) steps. Each slope falls by at most a factor of
two per step, and \(W/18>2^{784}\), so every slope remains
strictly greater than one.

\medskip\noindent\textit{Realization.}
We have obtained a finite sequence of binary choices and a
class for the original \(x\) modulo \(2^u\). At clock \(u\) both
\(h=0\) and \(E=0\), giving equal grades and states. The strict
slope condition and \eqref{eq:lift} enforce both original floors
for every sufficiently large representative. The additional
congruence modulo \(3^b\) is compatible by the Chinese remainder
theorem, since \(\gcd(2^u,3^b)=1\).
\end{proof}

\section{Doubling, padding, and transfer}
Suppose a protected merger for \(\Smap\) has clock \(t\), endpoint
\(e\), and grade \(b\). Apply Lemma~\ref{lem:pair} with this \(b\)
and choose \(x\ge e\) from its class with \(x\equiv e\pmod{3^b}\).
The gap \(D\) is divisible by \(3^b\). Make two translated copies
of the original cohort, adding
\[
   2^t\,\frac{x-e}{3^b}\qquad\text{and}\qquad
   2^t\,\frac{x+D-e}{3^b},
\]
respectively, to every input in the corresponding copy.
These nonnegative lifts preserve all earlier floors and give
endpoints \(x\) and \(x+D\) at the old clock. Because the
endpoints differ, the two sets of starts are disjoint. The pair
suffix stays strictly above its own input, which is already
above all original starts in its copy. Both copies end at one
clock and grade and at one common value. Starting from the
singleton \(3\mapsto4\), this operation gives unbounded multiplicity.

Given any such cohort at \(t\), use one common nonnegative
\(2^t\)-lift so its shared endpoint is odd and greater than \(1\).
This is possible since the endpoint shift is an arbitrary
nonnegative multiple of the odd number \(3^b\). One common
odd step increases that endpoint and preserves all floors,
so the same multiplicity is attained at \(t+1\).
Iteration establishes the assertion for every sufficiently
large clock, not merely along a sequence of clocks.

Finally, extend the maps to \(\Z\).
Reflection gives \(\Tmap^p(-x)=-\Smap^p(x)\), with the same
parity word. Choose one integer \(q\) so that all
\(y=-x+q2^t\) are positive. Their first \(t\) departures have
the reflected parities, by \eqref{eq:lift}. At clock \(t\) all
end at \(-e+q3^b\). For any nonempty prefix of any reflected
and lifted trajectory, \eqref{eq:affine} with the plus sign gives
\[
  2^p(\Tmap^p(y)-y)=(3^{g_p}-2^p)y+A_p>0.
\]
Here \(3^{g_p}>2^p\) by the protection of the corresponding
minus prefix. Thus every strict personal floor is preserved in
the positive plus construction, proving Theorem~\ref{thm:main}.

\section*{Proof and AI disclosure}
The proof is self-contained and does not rely on code, exhaustive
search, or a computer-generated certificate. AI tools contributed
substantially to constructing the argument, checking it, and
drafting the text. Independent model review and exact integer
stress tests supported the preparation of this manuscript; neither
is a substitute for human peer review. This theorem is not claimed
to have been formalized in a proof assistant.

\end{document}